\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=1.09in]{geometry}
\usepackage{booktabs,array,enumitem,microtype}
\usepackage{tikz}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={NP-completeness of Tiling Finite Regions with Four Wang Tiles},
  pdfauthor={Chao Yang and Jian Shen},
  pdfsubject={Combinatorics and computational complexity},
  pdfkeywords={Wang tiles, tileability, NP-completeness, Planar Monotone 3-SAT}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\theoremstyle{remark}
\newtheorem{example}{Example}
\newcommand{\tile}{\operatorname{Tile}}
\newcommand{\wordtile}[1]{\mathtt{#1}}
\newcommand{\sat}{\textsc{Planar Monotone 3-SAT}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=4pt}
\renewcommand{\arraystretch}{1.14}

\definecolor{ink}{gray}{0}
\definecolor{steel}{gray}{.12}
\definecolor{gridcol}{gray}{.36}
\definecolor{mist}{gray}{.985}
\definecolor{light}{gray}{.85}
\definecolor{sand}{gray}{.78}
\definecolor{ocean}{gray}{.03}
\definecolor{brick}{gray}{.20}
\newcommand{\rectrun}[4]{\foreach \xx in {#2,...,#3}
   {\filldraw[fill=#4,draw=gridcol,line width=.36pt]
    (\xx-.5,#1-.5) rectangle ++(1,1);}}
\newcommand{\ptmark}[2]{\fill (#1,#2) circle[radius=2.35pt];}
\newcommand{\othermark}[2]{\draw[fill=white,line width=.8pt]
  (#1,#2) circle[radius=2.25pt];}
\newcommand{\terminal}[2]{%
  \filldraw[draw=gridcol,fill=sand,line width=.36pt]
    (#1-.5,#2-.5) rectangle ++(1,1);
  \draw[line width=1.15pt] (#1-.49,#2+.5)--++(.98,0);
  \ptmark{#1}{#2}}
\title{\vspace{-16pt}\bfseries\LARGE NP-completeness of Tiling Finite Regions\\[2pt]
       with Four Wang Tiles}
\author{Chao Yang\\[0.4em]
        \normalsize School of Mathematics and Statistics\\
        \normalsize Guangdong University of Foreign Studies\\
        \normalsize Guangzhou 510006, China
        \and
        Jian Shen\\[0.4em]
        \normalsize Department of Mathematics\\
        \normalsize Texas State University\\
        \normalsize San Marcos, TX 78666}
\date{}
\begin{document}
\maketitle
\vspace{-9pt}
\begin{abstract}
Yang and Zhang asked whether there is a fixed set of four Wang tiles for
which tiling finite regions with prescribed boundary colors is NP-complete.
We answer this question affirmatively. Two colors suffice, the region may
be required to be edge-connected, and a fixed local rule determines all
boundary colors from the shape of the region. For our four tiles, a tiling
is equivalent to marking one cell in each maximal horizontal run so that
a mark continues down its column as long as the next cell is present and
can end only in a run of length one. We use this characterization to reduce
Planar Monotone 3-SAT to the tiling problem.
\end{abstract}

\noindent\textit{Keywords.} Wang tiles, finite regions, NP-completeness, planar satisfiability.\\
\textit{2020 Mathematics Subject Classification.} 52C20, 68Q17.

\section{Introduction}\label{sec:intro}

A \emph{Wang tile} is a unit square with a color assigned to each of its
four sides. A region \(R\) consists of finitely many cells of the square
grid and may have holes. A unit edge of a cell is \emph{exposed} if it
belongs to no other cell of \(R\). Following Yang and Zhang~\cite[p.~2]{YZ},
we prescribe a color on each exposed edge, including those along holes.

For a fixed set \(W\) of Wang tiles, let \(\tile(W)\) denote the following
decision problem. Given \(R\) with these boundary colors, can one place a
tile of \(W\) in each cell so that the colors agree on every common edge
and match all prescribed colors? Only translations are allowed, and each
tile type is available in unlimited supply. The cells and exposed unit
edges are listed explicitly.

Beauquier, Nivat, R\'emila and Robson~\cite[Theorem~1]{BNRR} proved that
tiling finite regions with a horizontal bar of length three and a vertical
bar of length two is NP-complete. As Yang and Zhang~\cite[p.~2]{YZ}
observed, this gives five Wang tiles. Cut both bars into unit squares, use
a distinct color for each of the three cuts, and give the remaining sides
and the region boundary a common fourth color. Each cut color forces the
two pieces incident with that cut to be put back together.

Yang and Shen~\cite[Theorem~1]{YS} proved that it is NP-complete to decide
whether a finite simply connected region can be tiled by translations of
the rectangles \(26\times1\), \(30\times1\) and \(7\times2\).
This holds even when the cells in each nonempty row form an interval.

For general regions, Yang and Zhang~\cite[Theorem~5]{YZ} gave
polynomial-time algorithms for all sets of two or three Wang tiles. In Problem~2, Yang and
Zhang~\cite[p.~15]{YZ} asked whether four tiles suffice for NP-completeness.
We give such a set.

Write a tile as a word in the order north, east, south, west. By a
\emph{run} we mean a maximal interval of consecutive cells of \(R\) in one
row. We call a run of length one and its sole cell a \emph{singleton}.
Let
\[
             W_0=\{\wordtile{0000},\wordtile{0011},
                     \wordtile{0101},\wordtile{1011}\}.
\]

\begin{theorem}\label{thm:main}
The problem \(\tile(W_0)\) is NP-complete. It remains NP-complete for
edge-connected regions with the following boundary colors. Give color
\(1\) to each exposed west edge and to each exposed south edge of a
singleton. Give color \(0\) to every other exposed edge.
\end{theorem}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \i/\nn/\ee/\ss/\ww/\word in {0/0/0/0/0/0000,1/0/0/1/1/0011,2/0/1/0/1/0101,3/1/0/1/1/1011}{
 \begin{scope}[shift={(\i*2.8,0)}]
 \fill[mist] (-.79,-.79) rectangle (.79,.79);
 \ifnum\nn=1\fill[light] (0,0)--(-.79,.79)--(.79,.79)--cycle;\fi
 \ifnum\ee=1\fill[light] (0,0)--(.79,.79)--(.79,-.79)--cycle;\fi
 \ifnum\ss=1\fill[light] (0,0)--(.79,-.79)--(-.79,-.79)--cycle;\fi
 \ifnum\ww=1\fill[light] (0,0)--(-.79,-.79)--(-.79,.79)--cycle;\fi
 \draw[gridcol,thin] (-.79,-.79)--(.79,.79) (-.79,.79)--(.79,-.79);
 \draw[ink,semithick] (-.79,-.79) rectangle (.79,.79);
 \foreach \x/\y/\v in {0/.52/\nn,.52/0/\ee,0/-.52/\ss,-.52/0/\ww}{
 \ifnum\v=1\node[font=\bfseries,color=ocean] at (\x,\y) {1};\else\node[color=steel] at (\x,\y) {0};\fi}
 \node[font=\ttfamily\small] at (0,-1.09) {\word};
 \end{scope}}
\end{tikzpicture}
\caption{The four tiles of \(W_0\). The two tiles with south color \(1\)
mark cells.}\label{fig:tiles}
\end{figure}

For the restricted instances of Theorem~\ref{thm:main}, the shape alone
determines all prescribed colors. The boundary condition is essential.
If all exposed edges were free, copies of \(\wordtile{0000}\) would tile
every region.

In the two-bar construction of Beauquier, Nivat, R\'emila and
Robson~\cite[Section~3]{BNRR}, the drawing of a planar formula determines
how the variable and clause regions are joined. We use the monotone
rectilinear drawing of de Berg and Khosravi~\cite{BK}. It allows us to test
each occurrence by a single horizontal run. The test uses a gap below the
interior of this run. This is where the freedom to leave holes is useful.

In Section~\ref{sec:mark} we describe the tilings by marked cells and
explain which choices represent a satisfying assignment. In
Section~\ref{sec:local} we construct the runs that make and test these
choices. In Section~\ref{sec:layout} we place the runs using the order of
the incidences in the drawing and show that the resulting region is
tileable exactly when the formula is satisfiable. Section~\ref{sec:example}
illustrates the construction.

\section{Marking one cell in each run}\label{sec:mark}

Write \(n,e,s,w\) for the four colors of a tile in the order used in
Figure~\ref{fig:tiles}. For \(n,e,s,w\in\{0,1\}\),
\begin{equation}\label{eq:bits}
        (n,e,s,w)\in W_0
        \quad\Longleftrightarrow\quad
        w=e+s\ \text{ and }\ n\le s ,
\end{equation}
where the addition is over the integers. Indeed, if \(s=0\), then \(n=0\)
and \(w=e\). If \(s=1\), then \(w=1\), \(e=0\), and \(n\) may have either
value. We call a cell \emph{marked} if its tile has south color \(1\).

\begin{lemma}\label{lem:marks}
Under the boundary rule in Theorem~\ref{thm:main}, tilings by \(W_0\) are
in one-to-one correspondence with markings satisfying the following three
conditions.
\begin{enumerate}
\item Each run has exactly one marked cell.
\item If there is a cell immediately below a marked cell, it is marked.
\item If there is no cell immediately below a marked cell, the marked
cell is a singleton.
\end{enumerate}
\end{lemma}
\begin{proof}
Consider a run of length \(m\). Let \(b_0,b_1,\ldots,b_m\) be the colors of
its successive vertical edges from left to right, and let \(s_i\) denote
the south color of its \(i\)-th cell. Since \(b_0=1\) and \(b_m=0\), it
follows from~\eqref{eq:bits} that
\[
       \sum_{i=1}^m s_i
        =\sum_{i=1}^m(b_{i-1}-b_i)
        =b_0-b_m=1 .
\]
This proves (i). The north color of a cell immediately below a mark is
\(1\). Thus \(n\le s\) gives (ii). The rule for an exposed south edge gives
(iii).

Conversely, assign south color \(1\) to the marks and \(0\) to all other
cells. If the mark in a run is at position \(k\), put \(b_i=1\) for
\(0\le i<k\) and \(b_i=0\) for \(k\le i\le m\). Set the north color of
each cell equal to the south color of the cell above it, or to \(0\) if
there is no such cell. Condition (ii) gives \(n\le s\), and the definition
of \(b_i\) gives \(w=e+s\). Since (i) marks every singleton, (iii) gives
exactly the required south boundary colors. All colors are forced by the
marking.
\end{proof}

We use \sat{} in the form proved NP-complete by de Berg and
Khosravi~\cite{BK}. For the precise input and proof see Khosravi
Dehkordi~\cite[pp.~21--23, Theorem~2.2]{K}. A formula is given in
conjunctive normal form. Each clause has at most three literals, either
all positive or all negative. A crossing-free rectilinear drawing of
the variable--clause incidence graph is part of the input. After a rotation,
the variable rectangles lie along a vertical line, the positive clause
rectangles lie to its left, the negative ones to its right, and the
incidences are horizontal segments. Allowing two-literal clauses matters.
Pilz~\cite[Corollary~13]{Pilz} proved that every monotone planar formula
with at least three distinct variables in each clause is satisfiable.

Here is the idea of the reduction. For each variable we choose one of two
columns. The left column is chosen when the variable is false and the
right column when it is true. Thus the chosen column is on the side
containing the \emph{false} occurrences of the variable. For each clause
we choose one of its occurrences. At each occurrence we test the
corresponding clause column against the variable column on that side.
The test forbids choosing both. Consequently a clause must choose a true
literal. The difficulty is to satisfy all tests involving an unchosen column
simultaneously.

\section{Choosing and testing columns}\label{sec:local}

Number the columns from left to right and the rows from top to bottom.
For integers \(a\le b\), let \([a,b]\) denote the set of integers from
\(a\) through \(b\). We specify a part of a region by listing its runs
in each row. In this section we assume that the runs remain maximal
and that all contacts between consecutive rows are as specified.
Section~\ref{sec:layout} verifies both assumptions. We first construct
each part with no incoming mark from above, except where specified.
At a cut between parts the marks in the last row must continue into
the next part according to Lemma~\ref{lem:marks}.

\subsection{Selecting a column}

A \emph{selector} has \(k\) candidate columns, where \(1\le k\le3\).
Write these columns in increasing order as \(a\), as \(a,b\), or as
\(a,b,c\), with consecutive differences at least \(12\). For an integer
\(u\), the selector consists of the three rows in Table~\ref{tab:select}.
We say that the mark in row \(u\) \emph{chooses} its column.

\begin{table}[htb]
\centering
\caption{Runs of a selector. Each displayed interval is a separate run.}\label{tab:select}
\begin{tabular}{cccl}
\toprule
\(k\)&Row \(u\)&Row \(u+1\)&Row \(u+2\)\\
\midrule
1&\([a,a]\)&\([a,a+2]\)&\([a,a+2]\)\\
2&\([a,b]\)&\([a-2,a],\ [b,b+2]\)&\([a-2,a],\ [b,b+2]\)\\
3&\([a,c]\)&\([a-2,b],\ [c,c+2]\)&\([a-2,a],\ [b,b+2],\ [c,c+2]\)\\
\bottomrule
\end{tabular}
\end{table}

For each candidate \(x\), let \(h\in\{-1,1\}\) be such that the run
containing \(x\) in row \(u+2\) consists of \(x,x+h,x+2h\). We call
\(x+2h\) its \emph{auxiliary column}.

\begin{lemma}\label{lem:selector}
The chosen column is a candidate, and its mark continues through row
\(u+2\). Conversely, each candidate can be chosen with all the other
runs of row \(u+2\) marked in their auxiliary columns.
\end{lemma}
\begin{proof}
The only possible singleton in the first two rows is the top cell
for \(k=1\), which has a cell below it. Lemma~\ref{lem:marks} thus
forces the top mark through both lower rows. For \(k=1,2\) the common columns of all three rows are the
candidates. For \(k=3\) the first two rows have the columns
\([a,b]\cup\{c\}\) in common. Intersecting with the third row leaves
precisely \(a,b,c\).

For \(k=1\) mark \(a\) throughout. For \(k=2\) use the pair
\((a,b+2)\) in both lower rows if \(a\) is chosen and \((a-2,b)\)
if \(b\) is chosen. For \(k=3\), Figure~\ref{fig:select} gives the
three markings. In row \(u+1\) use \((a,c+2)\), \((b,c+2)\), or
\((a-2,c)\) according as \(a,b\), or \(c\) is chosen. In the last
row keep these two marks and put the third in the auxiliary column
of the remaining run.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.395cm,y=-.395cm]
\foreach \i/\labeltext in {0/{a},1/{b},2/{c}}{
\begin{scope}[shift={(0,4.4*\i)}]
 \rectrun{0}{0}{24}{mist}
 \rectrun{1}{-2}{12}{mist}\rectrun{1}{24}{26}{mist}
 \rectrun{2}{-2}{0}{light}\rectrun{2}{12}{14}{light}\rectrun{2}{24}{26}{light}
 \pgfmathtruncatemacro{\colsel}{12*\i}
 \foreach \r in {0,1,2}{\ptmark{\colsel}{\r}}
 \ifnum\i=0\othermark{26}{1}\othermark{14}{2}\othermark{26}{2}\fi
 \ifnum\i=1\othermark{26}{1}\othermark{-2}{2}\othermark{26}{2}\fi
 \ifnum\i=2\othermark{-2}{1}\othermark{-2}{2}\othermark{14}{2}\fi
 \node[anchor=east,color=ink,font=\small] at (-3,1) {Choose \(\labeltext\)};
 \ifnum\i=0 \foreach \x/\txt in {0/a,12/b,24/c}{\node[font=\small,color=ink] at (\x,-1.22){\(\txt\)};}\fi
\end{scope}}
\end{tikzpicture}
\caption{The three choices when \(k=3\). Solid dots follow the chosen
column. Open circles give the other marks. Each shaded run leads to a
separate track.}\label{fig:select}
\end{figure}

\subsection{Continuing a mark and allowing a test}

A \emph{track} below candidate \(x\) has a main run containing \(x\)
in every row until the last pair of singletons. A mark at \(x\) must
therefore stay in that column. On an unchosen track we must allow a
mark to enter from a horizontal run at any of several tests. We let
the old mark end in a singleton and start a new one in the main run.

Let \(d\in\{-1,1\}\) point toward the tests. On this track use the local
position \(j\) for column \(x+jd\). Reversing \(d\) reflects the shape
and leaves the tile orientations and the boundary rule unchanged.

The main runs occupy rows \(u+3,\ldots,L\), where \(L\ge u+4\).
All these rows are ordinary, with main run \([-2,0]\), except for
the triples of rows described below. For each test row \(t\) require
\[
            u+7\le t,\qquad t+3\le L .
\]
Distinct tests of the track are at least six rows apart. At each test
use the following three rows. A \emph{stop} is a separate singleton
with no cell immediately below it.
\begin{equation}\label{eq:test}
\begin{array}{c|ccc}
  \text{Row} & t & t+1 & t+2\\ \hline
  \text{Main run} &[0,4]&[0,2]&[-2,0]\\
  \text{Stop} &-2&4&2
\end{array}
\end{equation}
Add a stop at \(2\) in row \(u+3\) if \(h=d\). Finish the track with
just two stops, at \(-2\) and \(0\), in row \(L+1\). All stops are
marked. We also allow a track without tests.

The chosen column has a central mark, at \(0\), in every main run.
For an unchosen column take the auxiliary mark of Lemma~\ref{lem:selector}.
If \(h=-d\), it continues at \(-2\) in row \(u+3\). If \(h=d\), it
ends at the stop at \(2\) and we start a mark at \(-2\) in the main
run. In both cases we can use \(-2\) up to the first test. At the end
of the track either \(-2\) or \(0\) leads to a stop.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.51cm,y=-.51cm]
\foreach \i/\lbl in {0/Chosen,1/Idle}{
 \begin{scope}[shift={(14*\i,0)}]
 \node[font=\small\bfseries,color=ink] at (1,-2.45) {\lbl};
 \foreach \j in {-2,-1,0,1,2,3,4}{\node[font=\scriptsize,color=steel] at (\j,-1.23){\(\j\)};}
 \foreach \r/\lab in {0/{t-1},1/{t},2/{t+1},3/{t+2},4/{t+3}}{
 \node[anchor=east,font=\small] at (-2.95,\r){\(\lab\)};}
 \foreach \r in {0,3,4}{\rectrun{\r}{-2}{0}{mist}}
 \rectrun{1}{0}{4}{light}
 \rectrun{2}{0}{2}{mist}
 \terminal{-2}{1}\terminal{4}{2}\terminal{2}{3}
 \ifnum\i=0
  \foreach \r in {0,...,4}{\ptmark{0}{\r}}
 \else
  \othermark{-2}{0}\othermark{4}{1}\othermark{2}{2}\othermark{-2}{3}\othermark{-2}{4}
 \fi
 \end{scope}}
\end{tikzpicture}
\caption{Two ways to mark a track at a test. The numbers are local
positions. A heavy lower edge indicates a stop. The idle marking on the
right can receive a mark from above position \(4\) in row \(t\).}
\label{fig:track}
\end{figure}

In an ordinary row the main mark can occur only at \(-2\) or \(0\).
Indeed, a mark at \(-1\) would have to continue to the next test row
or to row \(L+1\), both of which omit \(-1\). Give an ordinary row
state \(0\) for a main mark at \(-2\) and state \(1\) for one at \(0\).
For a test in row \(t\), let \(I\) and \(O\) be the states in rows
\(t-1\) and \(t+3\), respectively. Besides the contact at \(0\), the only contact above the
main run in row \(t\) is at \(4\). Put \(D=1\) if the cell above \(4\)
is marked and \(D=0\) otherwise. When \(D=0\) the main run may still
receive its own mark at \(4\).

\begin{lemma}\label{lem:track}
For given \(I,D,O\in\{0,1\}\), the three test rows admit a marking
consistent with these data if and only if
\begin{equation}\label{eq:state}
                    I\le O \qquad\text{and}\qquad I+D\le1 .
\end{equation}
In particular, a track with initial state \(0\) can remain in state
\(0\) between successive tests for any sequence of demands \(D\).
\end{lemma}
\begin{proof}
If \(I=1\), the central mark continues through all three rows. This
forces \(O=1\) and leaves no room for a second mark at \(4\). If
\(I=0\), the incoming mark ends at the stop at \(-2\) in row \(t\).

To see all the possibilities, let \(z_i\) be the main mark in row
\(t+i\), \(0\le i\le2\). The value \(z_0=3\) has no continuation.
A mark at \(1\) in either of the first two rows would have to reach
row \(t+2\), which omits \(1\). In the last row \(z_2=-1\) would
force the same position in the next ordinary row. Hence the full list
before imposing \(I\) and \(D\) is
\[
\begin{array}{c|l}
 z_0 & \text{possible pairs }(z_1,z_2)\\ \hline
 0 &(0,0)\\
 2 &(2,-2),\ (2,0)\\
 4 &(0,0),\ (2,-2),\ (2,0).
\end{array}
\]
Indeed, \(z_0=2\) forces \(z_1=2\), and a mark at \(4\) in row \(t\)
or at \(2\) in row \(t+1\) ends at the next stop. The mark at \(z_2\)
continues to row \(t+3\).

For \(I=1,D=0\) use \((0,0,0)\). For \(I=0\), either value of \(D\)
allows \((4,2,-2)\) for \(O=0\) and \((4,2,0)\) for \(O=1\).
Thus~\eqref{eq:state} suffices. Repeating \((4,2,-2)\) and marking
\(-2\) in all ordinary rows gives the \emph{idle marking} in
Figure~\ref{fig:track}.
\end{proof}

An unchosen track can acquire a central mark at a later test. We will
use the existence of the idle marking in one direction of the reduction
and the forced central marks of chosen tracks in the other.

\subsection{Testing two columns}

Let \(p<q\) be the centers of two tracks with \(q-p\ge12\). Take
\(d=1\) at \(p\) and \(d=-1\) at \(q\), and use the same test row
\(t\) for both. In row \(t-1\) insert a \emph{test run}
\[
                            [p+4,q-4].
\]
It has no neighbor above. Its only neighbors below are the two cells
under its endpoints, each in local position \(4\) of its track.

\begin{lemma}\label{lem:pair}
The test run and the two triples of test rows can be marked if and
only if at most one of the incoming states is \(1\). In that case both outgoing states can be taken equal
to the corresponding incoming states.
\end{lemma}
\begin{proof}
The run has \(q-p-7\ge5\) cells. By Lemma~\ref{lem:marks} its mark must
be at an endpoint. Use subscripts \(p,q\) to distinguish the two tracks.
The demands therefore satisfy
\[
         D_p+D_q=1,\qquad I_p+D_p\le1,\qquad I_q+D_q\le1 ,
\]
where the inequalities follow from Lemma~\ref{lem:track}. Hence
\(I_p+I_q\le1\). Conversely, mark the endpoint belonging to a track
with incoming state \(0\). Lemma~\ref{lem:track} allows each track to
keep its state, including when both states are \(0\).
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.50cm,y=-.50cm]
\foreach \i/\leftlabel/\rightlabel in {0/Chosen/Idle,1/Idle/Chosen}{
\begin{scope}[shift={(0,7.55*\i)}]
\node[font=\small\bfseries,color=ink] at (-.85,-1.15) {\leftlabel};
\node[font=\small\bfseries,color=ink] at (19,-1.15) {\rightlabel};
\node[font=\small,color=steel] at (9,-1.15) {Test run};
\foreach \r/\lab in {0/{t-1},1/{t},2/{t+1},3/{t+2},4/{t+3}}{
\node[anchor=east,font=\small] at (-3,\r){\(\lab\)};}
\foreach \r in {0,3,4}{\rectrun{\r}{-2}{0}{mist}\rectrun{\r}{18}{20}{mist}}
\rectrun{1}{0}{4}{light}\rectrun{1}{14}{18}{light}
\rectrun{2}{0}{2}{mist}\rectrun{2}{16}{18}{mist}
\rectrun{0}{4}{14}{sand}
\terminal{-2}{1}\terminal{4}{2}\terminal{2}{3}
\terminal{20}{1}\terminal{14}{2}\terminal{16}{3}
\ifnum\i=0
\foreach \r in {0,...,4}{\ptmark{0}{\r}}
\othermark{20}{0}\othermark{14}{1}\othermark{16}{2}\othermark{20}{3}\othermark{20}{4}
\ptmark{14}{0}
\else
\foreach \r in {0,...,4}{\ptmark{18}{\r}}
\othermark{-2}{0}\othermark{4}{1}\othermark{2}{2}\othermark{-2}{3}\othermark{-2}{4}
\ptmark{4}{0}
\fi
\end{scope}}
\end{tikzpicture}
\caption{A test with \(p=0\) and \(q=18\). The mark in the test run
must be over the idle track when the other track is chosen.}
\label{fig:pair}
\end{figure}

The gap below the test run in Figure~\ref{fig:pair} is essential.
For example, adding a singleton in column \(9\) of row \(t\) would allow
the test run to be marked over that singleton even if both tracks had
central marks. We next verify that the placement prevents every such
extra contact.

\newpage
\section{The reduction}\label{sec:layout}

Delete repeated copies of a literal within a clause, keeping just one
of the corresponding incidences. Omit variables of degree zero.
If a clause is empty, use two horizontally adjacent cells. Their
run has no possible mark. For a formula with no clauses we use
a single cell, which is tileable. We may therefore
assume that every vertex of the incidence graph has positive degree.

\subsection{Two orders from the drawing}

Work first with a connected component of the incidence graph having
\(m\ge1\) occurrences. Replace each clause rectangle by a vertical segment
through its interior, extending the incidence segments inside the rectangle.
At the other end extend each incidence to the common variable axis inside
its variable rectangle. Call the height of an incidence its \emph{contact}.
Shorten each clause segment to the span of its contacts, possibly a
single point.

Order the incidences from top to bottom, breaking ties on opposite sides
arbitrarily. The occurrences of each variable form one consecutive block.
On the same side two incidences at the same height would overlap.
On each side separately give the clauses consecutive ranks starting at
\(1\), in order of increasing distance from the axis. Segments at equal
distances have disjoint spans, so ties between them may be broken either way.

\begin{lemma}\label{lem:order}
Suppose that clauses \(A\) and \(B\) are on the same side and that \(A\)
has smaller rank. No contact of \(B\) lies in the closed span of the
contacts of \(A\).
\end{lemma}
\begin{proof}
For equal distances the spans are disjoint. Otherwise the horizontal
segment leading to such a contact of \(B\) would intersect the vertical
segment of \(A\). Breaking a tie on opposite sides preserves the order
on each side.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.98cm,y=-.74cm,line cap=round,line join=round]
\begin{scope}
\node[font=\sffamily\footnotesize\bfseries,color=ink] at (0,-.86) {A rectilinear drawing};
\foreach \y/\z in {0/1,1.55/2,3.1/3,4.65/4,6.2/5}{
 \filldraw[fill=mist,draw=steel,rounded corners=2pt] (-.39,\y-.54) rectangle (.39,\y+.54);
 \node at (0,\y){\(\scriptstyle X_{\z}\)};}
\foreach \s/\col in {-1/ocean,1/brick}{
 \draw[\col,line width=2.4pt] (3.05*\s,-.33)--(3.05*\s,6.53);
 \foreach \y in {-.33,3.1,6.53}{\draw[\col,line width=.8pt] (.39*\s,\y)--(3.05*\s,\y);}
 \foreach \i in {0,1,2,3}{
  \pgfmathsetmacro{\dist}{1.12+0.425*\i}
  \pgfmathsetmacro{\up}{1.55*\i+.34}
  \pgfmathsetmacro{\low}{1.55*\i+1.21}
  \draw[\col,line width=2.4pt] (\dist*\s,\up)--(\dist*\s,\low);
  \draw[\col,line width=.8pt] (.39*\s,\up)--(\dist*\s,\up) (.39*\s,\low)--(\dist*\s,\low);
 }}
\node[font=\sffamily\footnotesize,color=ocean] at (-1.8,7.18) {positive};
\node[font=\sffamily\footnotesize,color=brick] at (1.8,7.18) {negative};
\end{scope}
\begin{scope}[shift={(8.45,0)}]
 \node[font=\sffamily\footnotesize\bfseries,color=ink] at (.6,-.86) {One positive clause};
 \filldraw[fill=light,draw=ocean,rounded corners=1pt] (-2.29,-.2) rectangle (1.05,.28);
 \node[font=\footnotesize,color=ink] at (-.62,.04){selection};
 \foreach \x/\y/\lab in {.8/1.5/1,-.6/3.65/2,-2/5.8/3}{
  \draw[ocean,line width=1.3pt] (\x,.28)--(\x,\y+.46);
  \draw[steel,line width=1.05pt] (\x,\y)--(3.03,\y);
  \fill[ink] (\x,\y) circle (1.9pt);
  \draw[ocean,line width=1.3pt] (\x-.09,\y+.46)--(\x+.09,\y+.46);
  \node[anchor=west,font=\small] at (3.1,\y) {\(t_{\lab}-1\)};
 }
 \node[font=\sffamily\footnotesize,color=steel] at (.6,7.18) {toward the variables \(\longrightarrow\)};
\end{scope}
\end{tikzpicture}
\caption{The left drawing shows five variables \(X_1,\ldots,X_5\) and
their clauses (thick segments). On the right, a positive clause has
test rows \(t_1<t_2<t_3\). Each horizontal test run is one row above
its test. The nearer tracks end before the later tests.}\label{fig:order}
\end{figure}

\newpage
\subsection{Coordinates}

Give the \(i\)-th occurrence in the order from top to bottom test row
\(20i\), for \(1\le i\le m\). The actual distances in the drawing are
no longer needed. Figure~\ref{fig:order} illustrates the two orders
and the placement of one clause.

\paragraph{Variables.}
For each variable let \(t_{\min}\) and \(t_{\max}\) be its first and
last test rows. Use a two-column selector and two tracks with
\[
     u=t_{\min}-8,\qquad L=t_{\max}+3,\qquad
     (x,d)=(-8,-1)\ \text{or}\ (8,1).
\]
The track at \(-8\) has the positive occurrences as its tests and the
one at \(8\) has the negative occurrences. Include both tracks even
when all occurrences have the same sign.

\paragraph{Clauses.}
Let a clause of rank \(r\) have \(k\) occurrences in test rows
\(t_1<\cdots<t_k\). Put \(\sigma=-1\) for a positive clause and
\(\sigma=1\) for a negative clause. For occurrence \(i\) in this clause
use the column \(x_i\) and last main row \(L_i\) given by
\begin{equation}\label{eq:place}
   x_i=\sigma\bigl(64r+16(i-1)\bigr),\qquad
   L_i=t_i+3,\qquad 1\le i\le k .
\end{equation}
Use a common selector starting at \(u=t_1-8\). For
Table~\ref{tab:select} sort the columns in increasing order, which
reverses the occurrence order for positive clauses. Keep occurrence
\(i\) associated with \(x_i\). Its track has direction \(d=-\sigma\)
and just one test, in row \(t_i\).

\paragraph{Occurrences.}
For each \(i\) join the tracks at \(x_i\) and \(8\sigma\) by the test
run of Section~\ref{sec:local} in row \(t_i-1\). The two tracks face
each other and their centers are at least \(64-8=56\) columns apart.
Every test is at least eight rows below its selector's first row.
Consecutive tests are separated by at least \(20\) rows. Thus all
spacing requirements within a track hold.

Table~\ref{tab:symbols} summarizes the notation used to specify the
region and its markings.
\begin{table}[!htb]
\centering\small
\caption{Notation for the construction.}\label{tab:symbols}
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning\\
\midrule
\(u,L\) & First row of the selector and last main row of a track\\
\(x,h\) & Candidate column and direction from \(x\) to its auxiliary column\\
\(d,j\) & Direction toward the tests and local position in column \(x+jd\)\\
\(t\) & Row of a test, with the horizontal test run in row \(t-1\)\\
\(p,q\) & Left and right centers of the two tracks being tested\\
\(I,O\) & States of a track in rows \(t-1\) and \(t+3\)\\
\(D\) & Demand from the endpoint of the test run above position \(4\)\\
\(r,\sigma\) & Rank of a clause on its side and sign of its column coordinates\\
\(t_i,x_i,L_i\) & Test row, column and last main row for occurrence \(i\) of a clause\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Separation and connectivity}

\begin{lemma}\label{lem:space}
Every listed run is maximal. Every stop has its south edge exposed.
The only vertical contacts of each test run are with the two cells
immediately below its endpoints.
\end{lemma}
\begin{proof}
First omit the test runs. The two tracks of a variable and its selector
lie in columns \([-12,12]\). The rows of this variable range from
\(t_{\min}-8\) to \(t_{\max}+4\). Since the occurrences form a block,
the first occupied row of the next variable exceeds the last occupied
row of this one by at least \(20-8-4=8\).

The cells of a clause of rank \(r\), including the selector, have
absolute column numbers between \(64r-4\) and \(64r+36\).
On one side the difference between the nearest bounds for successive
ranks is \(64-4-36=24\). Within one clause or variable the track
centers differ by at least \(16\), and every track stays within four
columns of its center. Table~\ref{tab:select} separates the selector
runs, with each last run meeting only its own track below it.

Every stop is separated from the main run or the other final stop by
at least one missing cell. The rows immediately below the stops
\(-2,4,2\) in~\eqref{eq:test} have main runs \([0,2],[-2,0],[-2,0]\),
respectively. No stop in the following row is in the same position.
The initial stop at \(2\), if present, is followed by an ordinary row,
and each final stop is below the last main run.

Now insert a test run for a clause of rank \(r\) with test row \(t\).
We need only check rows \(t-2,t-1,t\). No other test run meets these
rows. By Lemma~\ref{lem:order}, the span of each smaller rank on the
same side is entirely above or entirely below this contact. Its last
occupied row is at most \(t-20+4=t-16\) or its first occupied row is
at least \(t+20-8=t+12\). Larger ranks lie beyond the tested clause.
The opposite side of the axis is disjoint from the test run.

In the clause itself, tracks nearer the axis have ended by row \(t-16\)
by~\eqref{eq:place}. More distant tracks stay at least \(16-4=12\)
columns beyond the tested center. The other track of the variable is
across the axis. Both selectors have ended by row \(t-6\). Thus only
the facing tracks, say at \(p<q\), remain to be checked. In rows
\(t-2,t-1\) they occupy \([p-2,p]\) and \([q,q+2]\). This gives a
gap on each side of \([p+4,q-4]\) and no cell above it. In row \(t\)
the two main runs are \([p,p+4]\) and \([q-4,q]\), and the stops lie
outside them. Their only contacts with the test run are at \(p+4\)
and \(q-4\), as required.
\end{proof}

Each selector joins all its tracks by way of their central columns.
Each stop has a cell above it, and each test run joins the two tracks
it tests. Thus each connected component of the incidence graph gives
an edge-connected region.

Translate these component regions so that their top rows agree in
height and successive bounding boxes are separated by three empty
columns. In the row just above them insert one run extending from one
column to the left of the leftmost top cell through the rightmost top
cell. We use this convention even for one component. The resulting
region is edge-connected. Give it the boundary colors in
Theorem~\ref{thm:main}.

Any markings of the components extend to the new run. Mark it above
any marked top cell. Conversely, removing this run from a marking
changes neither a remaining run nor any of its southern neighbors.
Hence the components retain valid markings. When passing back to tiles
by Lemma~\ref{lem:marks}, set each newly exposed north edge to \(0\).
This last step may change a tile in a top row.

\subsection{Correctness and size}

Interpret the choice of \(-8\) for a variable as false and \(8\) as true.
A choice of \(x_i\) for a clause designates its \(i\)-th occurrence.
These coordinates are local to the component before translation.
The positions of all runs, including the stops, and all boundary colors
are independent of the choices.

\begin{lemma}\label{lem:extension}
Fix an assignment of the variables and designate one occurrence in
each clause. The resulting selector choices extend to a tiling if and
only if every designated literal is true under the assignment.
\end{lemma}
\begin{proof}
Suppose the choices extend to a tiling. Pass to the marking and remove
the connecting run. At a designated occurrence the clause track is
chosen. Its central column is present from the top of its selector
through the test, so Lemma~\ref{lem:marks} forces its incoming state
to be \(1\). If the literal were false, the variable would have chosen
the track on the same side. Indeed, a false positive literal has its
variable set to false, and a false negative literal has its variable
set to true. The second incoming state would also be \(1\), contrary
to Lemmas~\ref{lem:pair} and~\ref{lem:space}.

Conversely, suppose every designated literal is true. Use
Lemma~\ref{lem:selector} at every selector. Mark every chosen track
centrally and use the idle marking of Lemma~\ref{lem:track} on every
unchosen track. At a designated occurrence the variable track is idle.
At an undesignated occurrence the clause track is idle. Thus we may
mark each test run at an endpoint over an idle track. These choices
work simultaneously since the same idle marking accepts either demand
at every test. By Lemma~\ref{lem:space} there are no other contacts
to satisfy. Extend to the connecting run and apply Lemma~\ref{lem:marks}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
A satisfying assignment allows us to designate a true occurrence in
each clause. Conversely, every tiling gives a choice at each selector
by Lemma~\ref{lem:selector}, and Lemma~\ref{lem:extension} makes the
resulting assignment satisfy every clause. Thus the construction
preserves satisfiability in both directions.

For a component with \(m\) occurrences the cells before joining lie in
\[
               |x|\le64m+36,\qquad 12\le y\le20m+4 ,
\]
where \(y\) is the row number. If \(M\) is the total number of
occurrences, the sum of the component widths and the greatest height
are both \(O(M)\). There are at most \(M\) components. The gaps between
them and the extra row give a bounding box of area \(O(M^2)\).
Sorting incidences and clauses, listing the cells and inspecting their
neighbors to color the boundary take polynomial time. The reduction
from \sat{} proves NP-hardness under the stated restrictions.

Finally, a certificate specifies one of the four tiles at every cell.
Checking all shared and exposed unit edges takes polynomial time.
Even if only the colored boundary unit edges are listed, each occupied
row has two exposed vertical edges and each occupied column has two
exposed horizontal edges. For \(B\) boundary edges there are therefore
at most \(B^2/16\) cells, by the arithmetic--geometric mean inequality.
One can recover each row by pairing successive exposed vertical edges
from left to right. Thus \(\tile(W_0)\) belongs to NP.
\end{proof}

\section{Examples}\label{sec:example}

\begin{example}\label{ex:one}
For the clause \(X_1\lor X_2\lor X_3\), take the assignment
\((0,1,0)\) and designate \(X_2\). The variable selectors choose
\(-8,8,-8\), respectively. In the order of their tests the clause
columns are \(-64,-80,-96\), with \(-80\) chosen. Figure~\ref{fig:whole}
gives the entire marking. In rows \(19,39,59\) the three test runs
are marked at \(-60,-12,-92\), respectively. Thus the first and third
test runs use their clause endpoints and the middle one uses its
variable endpoint.
\end{example}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.128cm,y=-.128cm]
\foreach \yy/\aa/\bb/\mm in {%
11/-97/8/-80,12/-96/-64/-80,12/-8/8/-8,13/-98/-80/-80,13/-64/-62/-62,13/-10/-8/-8,%
13/8/10/10,14/-98/-96/-98,14/-80/-78/-80,14/-64/-62/-62,14/-10/-8/-8,14/8/10/10,%
15/-98/-96/-98,15/-82/-80/-80,15/-78/-78/-78,15/-66/-64/-66,15/-62/-62/-62,15/-10/-10/-10,%
15/-8/-6/-8,15/6/8/6,15/10/10/10,16/-98/-96/-98,16/-82/-80/-80,16/-66/-64/-66,%
16/-8/-6/-8,16/6/8/6,17/-98/-96/-98,17/-82/-80/-80,17/-66/-64/-66,17/-8/-6/-8,%
17/6/8/6,18/-98/-96/-98,18/-82/-80/-80,18/-66/-64/-66,18/-8/-6/-8,18/6/8/6,%
19/-98/-96/-98,19/-82/-80/-80,19/-66/-64/-66,19/-60/-12/-60,19/-8/-6/-8,19/6/8/6,%
20/-98/-96/-98,20/-82/-80/-80,20/-66/-66/-66,20/-64/-60/-60,20/-12/-8/-8,20/-6/-6/-6,%
20/6/8/6,21/-98/-96/-98,21/-82/-80/-80,21/-64/-62/-62,21/-60/-60/-60,21/-12/-12/-12,%
21/-10/-8/-8,21/6/8/6,22/-98/-96/-98,22/-82/-80/-80,22/-66/-64/-66,22/-62/-62/-62,%
22/-10/-10/-10,22/-8/-6/-8,22/6/8/6,23/-98/-96/-98,23/-82/-80/-80,23/-66/-64/-66,%
23/-8/-6/-8,23/6/8/6,24/-98/-96/-98,24/-82/-80/-80,24/-66/-66/-66,24/-64/-64/-64,%
24/-8/-8/-8,24/-6/-6/-6,24/6/6/6,24/8/8/8,25/-98/-96/-98,25/-82/-80/-80,%
26/-98/-96/-98,26/-82/-80/-80,27/-98/-96/-98,27/-82/-80/-80,28/-98/-96/-98,28/-82/-80/-80,%
29/-98/-96/-98,29/-82/-80/-80,30/-98/-96/-98,30/-82/-80/-80,31/-98/-96/-98,31/-82/-80/-80,%
32/-98/-96/-98,32/-82/-80/-80,32/-8/8/8,33/-98/-96/-98,33/-82/-80/-80,33/-10/-8/-10,%
33/8/10/8,34/-98/-96/-98,34/-82/-80/-80,34/-10/-8/-10,34/8/10/8,35/-98/-96/-98,%
35/-82/-80/-80,35/-10/-10/-10,35/-8/-6/-6,35/6/8/8,35/10/10/10,36/-98/-96/-98,%
36/-82/-80/-80,36/-8/-6/-6,36/6/8/8,37/-98/-96/-98,37/-82/-80/-80,37/-8/-6/-6,%
37/6/8/8,38/-98/-96/-98,38/-82/-80/-80,38/-8/-6/-6,38/6/8/8,39/-98/-96/-98,%
39/-82/-80/-80,39/-76/-12/-12,39/-8/-6/-6,39/6/8/8,40/-98/-96/-98,40/-82/-82/-82,%
40/-80/-76/-80,40/-12/-8/-12,40/-6/-6/-6,40/6/8/8,41/-98/-96/-98,41/-80/-78/-80,%
41/-76/-76/-76,41/-12/-12/-12,41/-10/-8/-10,41/6/8/8,42/-98/-96/-98,42/-82/-80/-80,%
42/-78/-78/-78,42/-10/-10/-10,42/-8/-6/-6,42/6/8/8,43/-98/-96/-98,43/-82/-80/-80,%
43/-8/-6/-6,43/6/8/8,44/-98/-96/-98,44/-82/-82/-82,44/-80/-80/-80,44/-8/-8/-8,%
44/-6/-6/-6,44/6/6/6,44/8/8/8,45/-98/-96/-98,46/-98/-96/-98,47/-98/-96/-98,%
48/-98/-96/-98,49/-98/-96/-98,50/-98/-96/-98,51/-98/-96/-98,52/-98/-96/-98,52/-8/8/-8,%
53/-98/-96/-98,53/-10/-8/-8,53/8/10/10,54/-98/-96/-98,54/-10/-8/-8,54/8/10/10,%
55/-98/-96/-98,55/-10/-10/-10,55/-8/-6/-8,55/6/8/6,55/10/10/10,56/-98/-96/-98,%
56/-8/-6/-8,56/6/8/6,57/-98/-96/-98,57/-8/-6/-8,57/6/8/6,58/-98/-96/-98,%
58/-8/-6/-8,58/6/8/6,59/-98/-96/-98,59/-92/-12/-92,59/-8/-6/-8,59/6/8/6,%
60/-98/-98/-98,60/-96/-92/-92,60/-12/-8/-8,60/-6/-6/-6,60/6/8/6,61/-96/-94/-94,%
61/-92/-92/-92,61/-12/-12/-12,61/-10/-8/-8,61/6/8/6,62/-98/-96/-98,62/-94/-94/-94,%
62/-10/-10/-10,62/-8/-6/-8,62/6/8/6,63/-98/-96/-98,63/-8/-6/-8,63/6/8/6,%
64/-98/-98/-98,64/-96/-96/-96,64/-8/-8/-8,64/-6/-6/-6,64/6/6/6,64/8/8/8%
}{
  \def\fillcol{mist}
  \ifnum\aa=\bb\def\fillcol{sand}\fi
  \ifnum\yy=11\def\fillcol{light}\fi
  \ifnum\bb=-12\def\fillcol{light}\fi
  \filldraw[draw=steel,fill=\fillcol,line width=.18pt] (\aa-.5,\yy-.5) rectangle (\bb+.5,\yy+.5);
  \draw[gridcol,line width=.085pt,step=.128cm,shift={(-.5,-.5)}] (\aa,\yy) grid (\bb+1,\yy+1);
  \fill[brick] (\mm-.39,\yy-.39) rectangle ++(.78,.78);
}
\foreach \x/\lab in {-96/{-96},-80/{-80},-64/{-64},-8/{-8},8/{8}}{
\node[color=steel,font=\scriptsize] at (\x,7){\(\lab\)};}
\foreach \y/\idx in {19/1,39/2,59/3}{
\node[anchor=west,color=ink,font=\small] at (12,\y){\(X_{\idx}\)};}
\node[font=\small,color=steel] at (-39,15.2){test of \(X_1\)};
\node[font=\small,color=steel] at (-44,35.2){test of \(X_2\)};
\node[font=\small,color=steel] at (-52,55.2){test of \(X_3\)};
\end{tikzpicture}
\caption{The \(931\) cells of Example~\ref{ex:one}. A dark square
marks one cell in each of the \(210\) runs. The uppermost run joins
the two selectors that start in row \(12\). The three shaded test
runs lie immediately above rows \(20,40,60\).}\label{fig:whole}
\end{figure}

\begin{example}\label{ex:nested}
For \(1\le i\le4\) take the two clauses \(X_i\lor X_{i+1}\) and
\(\neg X_i\lor\neg X_{i+1}\). Add the two clauses
\[
        X_1\lor X_3\lor X_5\qquad\text{and}\qquad
        \neg X_1\lor\neg X_3\lor\neg X_5 .
\]
The drawing on the left of Figure~\ref{fig:order} represents this
formula. The eight short clauses force consecutive variables to have
opposite values. In particular \(X_1=X_3=X_5\), which is incompatible
with the two long clauses. The region has no tiling.

Delete \(\neg X_4\lor\neg X_5\). The first three pairs still give
\(X_1=X_3=\neg X_4\). The two long clauses now force
\(X_5=\neg X_1=X_4\). Since \(X_4\lor X_5\) remains, both \(X_4\)
and \(X_5\) are true. The unique satisfying assignment is
\((0,1,0,1,1)\), so the new region is tileable.
\end{example}

For the cell counts in Table~\ref{tab:counts}, break ties in favor
of positive contacts. In Example~\ref{ex:nested} the short clauses on
each side have ranks in increasing order of \(i\). After deletion the
long negative clause has rank \(4\), while the long positive clause
still has rank \(5\).

\begingroup
\setlength{\intextsep}{7pt}
\begin{table}[htb]
\centering\small
\captionsetup{skip=5pt,justification=centering}
\renewcommand{\arraystretch}{1.02}
\caption{Cell counts by part of the region.\protect\\
Variable and clause counts
include their selectors, tracks and stops.}\label{tab:counts}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
 & Variables & Clauses & Test runs & Top run & Total\\
\midrule
One clause & 282 & 348 & 195 & 106 & 931\\
Ten clauses & \(2{,}595\) & \(5{,}679\) & \(4{,}374\) & 362 & \(13{,}010\)\\
After deletion & \(2{,}345\) & \(5{,}161\) & \(3{,}684\) & 362 & \(11{,}552\)\\
\bottomrule
\end{tabular}
\end{table}
\endgroup

Here is one way to obtain the counts. A selector on one, two or three
columns uses \(7,29,64\) cells, respectively, when the spacing is \(16\).
By~\eqref{eq:test} a test replaces nine ordinary cells by
\((5+1)+(3+1)+(3+1)=14\) cells. A variable with \(\ell\) occurrences has
\(20(\ell-1)+9\) main rows on each track. Counting the selector, ordinary
cells, extra cells at tests, two initial stops and four final stops gives
\[
         29+6\bigl(20(\ell-1)+9\bigr)+5\ell+6=125\ell-31 .
\]
For a clause, track \(i\) has \(t_i-t_1+9\) main rows, one test and
two final stops. This gives \(3(t_i-t_1)+34\) cells, plus one initial
stop if \(h=d\). Each test run contributes \(|x_i|-8-7\) cells.
For instance, in Example~\ref{ex:one} the clause contributes
\(64+34+94+154+2=348\) cells and the test runs contribute
\(49+65+81=195\). The top run occupies \([-97,8]\).

\subsection*{Supplementary checks}
\vspace{-3pt}

The proof of Theorem~\ref{thm:main} in
Sections~\ref{sec:mark}--\ref{sec:layout} is independent of computation.
The examples in Section~\ref{sec:example} serve solely to illustrate
the construction. Two programs checked these examples, including
the marking in Figure~\ref{fig:whole}.

\vspace{-6pt}
\phantomsection
\pdfbookmark[1]{AI-Use Statement}{ai-use}
\section*{AI-Use Statement}
\vspace{-3pt}
The authors devised the overall reduction strategy, designed and
developed the proofs, and directed the search for the four-tile
construction. ChatGPT assisted in finding the construction, checking the
arguments, writing and testing the programs for the supplementary checks,
and drafting the manuscript. The authors are completely responsible for
the content of the paper.

\vspace{-6pt}
\phantomsection
\pdfbookmark[1]{References}{references}
\begingroup
\fontsize{9.5pt}{11pt}\selectfont

\endgroup
\end{document}